\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc,calc}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A formalized proof of average-case hardness for Boolean formulas in NSUBEXP},pdfauthor={Yan Ru Pei},pdfkeywords={average-case hardness, Boolean formulas, NSUBEXP, nonuniform NC1, circuit lower bounds, Lean}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\NS}{\mathsf{NSUBEXP}}
\newcommand{\NC}{\mathsf{NC}^{1}}
\newcommand{\NT}{\mathsf{NTIME}}
\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\{0,1\}}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\src}[2]{\href{https://github.com/PeaBrane/nsubexp-average-lean/blob/10d10f6e44c1b51d902d7c8e8dce0deaa7652108/#1}{#2}}
\newcommand{\jet}[1]{\src{Jet/#1.lean}{\texttt{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\DM}{\mathsf{D}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\amp}{\operatorname{Amp}}
\newcommand{\samp}{\operatorname{Sample}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\rec}{\operatorname{rec}}
\title{A formalized proof of average-case hardness\\for Boolean formulas in \(\NS\)}
\author{Yan Ru Pei\\[.25em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a Lean proof of the qualitative average-case separation of JetBrains Research's AI Complexity Notes~4. One language in nondeterministic subexponential time has negligible uniform correlation with every polynomial-size binary formula on a common infinite set of lengths. The same lengths work for every fixed logarithmic depth bound. We obtain a polynomial-time test for explicit truth tables such that, at selected indices, at least one table passes and every passing table has large depth. A delayed search sets the time budget using only earlier indices. The tables supply challenges for checking a polynomial evaluation. If every stage has shallow circuits, the verifier can certify an entire hard truth table. At the first failure, it can certify a function whose amplification is already hard. Encoding both alternatives in the input length gives a single language without advice.
\end{abstract}

\section{One language and one set of lengths}
A circuit can fail on a single input yet predict almost every answer.
For a binary language \(L\), let \(L_n\) be its characteristic function on \(n\) bits. Measure prediction by
\[
  \rho(L_n,g)=\left|2\Pr_{x\sim\mathrm{Unif}(\bits^n)}[L_n(x)=g(x)]-1\right|.
\]
Thus the predictor and its complement have the same score. We use base-two logarithms and set
\[
 \NS=\bigcap_{r=1}^{\infty}\NT\!\left(2^{\fl{n^{1/r}}}\right).
\]

\begin{theorem}\label{thm:main}
There exist \(L\in\NS\) and an infinite set \(I\) of lengths such that for every positive integer \(a\), at every sufficiently large \(n\in I\),
\(\rho(L_n,g)\le n^{-a}\) whenever \(g\) has a Boolean formula with at most \(n^a\) input leaves or a Boolean circuit of depth at most \(a\log n\). Both bounds allow arbitrary binary gates. In particular, \(L\) lies outside nonuniform \(\NC\).
\end{theorem}

Input occurrences count with multiplicity and constants are free. The threshold may depend on \(a\). Taking \(a=10\), for example, bounds the success probability of every \(n^3\)-leaf predictor by \(1/2+1/(2n^{10})\) on the same sufficiently large lengths.

\paragraph{Earlier proofs.}
The informal average-case separation is due to JetBrains Research, Algorithms and Complexity Theory Lab~\cite{acn}. They state it just after Theorem~1.1 and give the time--hardness tradeoff in Section~4, parts (1) and (2) of the formal version of that theorem. We prove the consequence for every \emph{fixed} exponent and one language in the full intersection. We do not formalize that tradeoff, a prescribed growing exponent or the wide-gate extension. Kintali~\cite[Theorem~1.2]{kintali} proved the corresponding worst-case separation. His recursive evaluation algorithm enters here in the construction of hard witnesses.

The transfer in~\cite[Theorem~1.1]{transfer} starts with a hypothesis about the minimum depth of an accepted table. We prove the needed hypothesis, using the verifier from~\cite{worst}, and carry out the transfer with explicit field widths, circuit bounds and a single encoded verifier. We use a padded worst-case diagonal followed by amplification in the branch that certifies a whole table. This differs from the choice of an already average-case hard diagonal in~\cite{acn}. The present article expands~\cite{vone} and follows the checked construction in~\cite{artifact}. The two formalizations share the table algorithm. The argument here does not invoke the worst-case separation as a theorem.

\paragraph{Conventions.}
A binary circuit may compute any Boolean function at a gate of fan-in at most two. Unfolding it gives a formula of no greater depth. For intermediate estimates write \(\DM(f)\) for minimum depth over AND, OR, NOT and constants, with binary AND and OR. Parallel circuits may share inputs. Substituting functions of depth at most \(v\) adds at most \(v\) to depth. Unfolding to a tree gives a single-output description with at most \(2^d\) gates at depth \(d\) in this basis. The final passage to arbitrary gates is in Section~\ref{sec:time}. Write \(\ell(j)=1+\fl{\log j}\) for positive integers, with \(\ell(0)=1\).

For \(\NT(T)\) a deterministic multitape verifier and a constant \(C\) must satisfy the following equivalence. A word of length \(n\) belongs to the language exactly when some witness of length at most \(CT(n)+C\) is accepted within \(CT(n)+C\) steps. The verifier and \(C\) may depend on the root exponent. The language is fixed. Appendix~\ref{app:check} relates this convention to machines with a clock on every branch.

\subsection{Three functions with different jobs}
One might try to guess a hard table and amplify it directly. At an input where some accepted tables yield zero and others yield one, existential acceptance would instead compute their union. A correlation bound for each table gives no corresponding bound for the union. The proof separates three objects.
\begin{enumerate}
\item A guessed table \(T\) generates challenges. At suitable indices all its admissible choices defeat shallow distinguishers. We never ask them to agree with one another.
\item A fixed table \(H_b\) has worst-case depth greater than \(b\). There is a polynomial chain for each of its entries. The verifier tries to certify values of this chain.
\item At a break in the depth bound, a particular polynomial \(P_m\) can still be certified. An accurate predictor for its amplification would put the very next polynomial inside the depth bound.
\end{enumerate}
Pointwise soundness makes the chosen outputs independent of the guessed \(T\). We first establish the supply of challenges, then prove soundness and the two reconstruction statements, and finally define the language on all lengths.

\section{Minimum depth of an accepting table}\label{sec:witness}
\begin{proposition}\label{prop:records}
There is a fixed polynomial-time tester \(W\) on a unary index \(h\) and an explicit table \(T\) with
\[
 p(h)=h+c_0\fl{\log(h+2)}\quad\text{address bits},\qquad |T|=2^{p(h)}.
\]
For every positive integer \(k\) and every lower bound \(H\), some \(h\ge\max(k,H)\) satisfies
\begin{equation}\label{eq:record}
 \exists T\ W(h,T)=1,\qquad
 \forall T\quad W(h,T)=1\ \Longrightarrow\ \DM(T)>k^4\ell(h).
\end{equation}
Here \(T\) also denotes the Boolean function mapping an address to its bit, and acceptance includes the exact length check.
\end{proposition}
We call~\eqref{eq:record} a record at level \(k\). We prove the proposition without assuming any circuit containment.

\subsection{Selecting one instance per length}
The fine exponential hierarchy construction of CSLib Frontier~\cite{frontier} gives a binary language \(B\in\NT(2^h)\) and an integer \(e_0\) for which disagreement with each language in
\[
 \NT\!\left(\left\lfloor 2^h/(h+1)^{e_0+1}\right\rfloor\right)
\]
occurs arbitrarily late. For the tester we need the disagreement on a \emph{fixed} sequence \(u_h\in\bits^h\) computable in time polynomial in \(h\). Arbitrarily late disagreement by itself would leave a search over the entire slice.

For this step the faster class is taken in the multitape model of~\cite{frontier}. Its verifier characterization gives a deterministic checker linear in the paired input length. For a fixed constant \(C_0\), at every certificate length at least \(C_0\fl{2^h/(h+1)^{e_0+1}}+C_0\), membership is equivalent to acceptance of some certificate of that length. Padding a verifier preserves its original witness and simulation cutoffs. Only the extra bits are ignored. The certificate length used by the diagonal eventually exceeds this threshold, and its simulation budget includes an unbounded logarithmic factor to absorb the linear-time constant.

Here is the selection argument for that particular diagonal. It uses the interval simulation in the fine hierarchy proof~\cite{frontier}. For a sufficiently padded description \(w\) of a bounded verifier, set \(P=2|w|+1\). The words \(x_j\) on its interval are the delimited description followed by zeros, for
\[
 P\le j\le U=2^{H(P)}-1 ,
\]
where \(H(P)=2^{P+c_1}\) for the fixed simulator constant \(c_1\). On a sufficiently late such interval, write \(v(j)\) for the verifier's answer on \(x_j\) with its bounded guesses. The diagonal at \(x_j\) uses \(v(j+1)\) for \(j<U\), and at \(x_U\) exhausts the possible guesses at \(x_P\) and negates \(v(P)\). These are the simulation and terminal clauses of the lazy diagonal. The latter search is affordable at the long end of the interval. Agreement throughout would force all \(v(j)\) equal and \(v(U)=1-v(P)\).

To make one selector work for every verifier, maintain a stage start \(a\) and counter \(i\), initially zero. Use the binary digits of \(i\) padded to length \(a\) as the description \(w\). At length \(j\), delimit it, pad with zeros and truncate to length \(j\). Advance the stage at \(2^{H(2a+1)}\), setting the start to that length and incrementing \(i\). Writing \(\operatorname{size}(0)=0\) and \(\operatorname{size}(n)=\ell(n)\) otherwise, a new length \(n>0\) stays in this stage exactly when \(\operatorname{size}(\operatorname{size}(n)-1)\le 2a+1+c_1\). Iterating from zero to \(h\) takes polynomial time in \(h\), since the state is bounded by \(h\) and the horizon comparison is polynomial time. No endpoint of an unfinished interval need be written in unary. Each fixed code appears with arbitrarily much padding among the counters, by starting their low-order digits with its delimited code and appending zeros and a final one. Consequently the selected words contain entire intervals for each verifier arbitrarily late. The preceding contradiction now gives the required disagreement on the \(u_h\)'s.

\subsection{What the short verifier reads}\label{sub:reader}
By the quasilinear succinct Cook--Levin theorem of~\cite{frontier}, from \(u_h\) we obtain a polynomial-size decoder \(D_h\) for a 3-CNF formula satisfiable exactly when \(u_h\in B\). Both clause and variable addresses fit
\(p_*=h+c_*\fl{\log(h+2)}\) bits. For a circuit \(V\) computing an assignment, let \(C_V\) be the circuit on \(p_*\) bits that reads the three literals, evaluates \(V\) on their variable addresses and outputs one on a violated clause. Extra address bits are ignored.

\begin{lemma}[Short verifier, specialized from {\cite{worst}}]\label{lem:short}
Fix a polynomial size bound on \(V\) and a constant \(a\). There is a language in the faster class above which, on all sufficiently late selected inputs, has these properties.
\begin{enumerate}
\item Acceptance implies \(u_h\in B\).
\item It accepts if some satisfying \(V\) within the bound has every wire of \(C_V\) computable at depth at most \(a\ell(p_*)\).
\end{enumerate}
\end{lemma}
\begin{proof}
We recall the argument to specify which parts of the hypothesis are used. Put \(j=2^{\fl{(\log p_*)/64}}\) and \(l=\fl{p_*/(2j)}\). For every true wire in the second assertion, the shallow-function normal form~\cite[Theorem~6.3]{shallow} gives a disjoint sum of at most \(2^{j^2}\) products of \(j\) Boolean factors. Factor \(i\) misses a prescribed block of \(l\) bits. Indeed the linear views of the normal form on \(2p_*\) bits are fixed before the function. Each has kernel dimension at least \(p_*\) for large widths. For the coordinates of block \(i\), choose columns of an injective encoder in kernel \(i\), keeping them independent by greedy extension. Precompose the function with a linear left inverse and restrict the result to the encoding. This proves the required omissions. Disjointness lets us read the sum in the integers.

Guess \(V\) and all these tables. Let \(Y_v\) be the integer value represented at wire \(v\), even on arbitrary guesses. Sum over all addresses the squares of the input, gate and zero-output residuals, for instance \(Y_v-Y_{v_1}Y_{v_2}\) for AND. With \(r\) rows, each residual has magnitude at most \(4\cdot2^{2j^2}\). The whole sum is below \(2^{p_*+r+4j^2+4}\), so a zero residue modulo this power of two forces every equation. Induction through the gates proves soundness for arbitrary table bits. The disjoint representations provide completeness for the stated wires.

The uniform calculation of~\cite{worst}, implementing Kintali's recursion~\cite[Lemma~5.1]{kintali}, costs
\[
 \bigl(1+\text{tape length}+2^{p_*-j^2}\bigr)\poly(h)
\]
at the certificate lengths used here. To see where this parameter enters, include \(j^2\) suffix bits in the summation index. Each squared residual now has at most \(5j^2+4\) index bits, from the suffix, four wire choices and two monomial choices. Pairing words and using ranked subset convolution leaves two side tables and a correction on half as many words. Their combined output count is five times the parent count. Different selectors in the correction leave common ignored positions, so this reduction continues to one word. Over \(\log j\) levels the factor is polynomial. Compiling the requests and circuit once on \(O(j^{14})=o(p_*)\) bits permits polynomial preprocessing in the short table size. Replication and batched tape reads then cost only polynomial overhead per output. We use the uniform evaluation bound, including generation of the requests, from~\cite{worst}.

The witness tables occupy \(\poly(h)2^{p_*-l+j^2}\) bits. This and \(2^{p_*-j^2}\) are eventually below \(2^{h-\ell(h+1)^2}\), since \(l\gg j^2\gg\log^2 h\). Pad the guess to this latter length. Any fixed polynomial overhead still fits the faster class. The verifier is uniform for the fixed budget and needs no assumption on the complexity of unrelated functions.
\end{proof}

\subsection{Packing the assignment with the trace}
\begin{proof}[Proof of Proposition~\ref{prop:records}]
Use \(p_*\) address bits followed by \((3c_*+4)\fl{\log(h+2)}\) tag bits. Thus \(c_0=4c_*+4\). Tag zero gives the assignment value. The remaining occupied tags give the decoder inputs and gate values in order on that clause address. Unused tags give zero. The number of tags suffices for the bound \(c_*(h+1)^{c_*}+c_*\) on decoder size and for its inputs. The tester extracts the assignment, re-evaluates all clauses, and checks equality with this packing. This takes polynomial time in the explicit data. Positive instances have an accepted table.

Suppose an accepted table has depth at most \(a\ell(h)\) for fixed \(a=k^4\). Restricting tags and unused coordinates gives circuits of depth at most \(a\ell(h)+1\) for the assignment and each decoder wire. Unfold the assignment circuit from the output. Its size is polynomial in \(h\) for this fixed \(a\), and every wire of the unfolded circuit inherits the depth bound. In \(C_V\) each assignment copy receives decoder outputs, so their depths add. The final fixed clause test adds constant depth. The estimate used in the formal proof is \((2a+19)\ell(p_*)\) for every checker wire.

Apply Lemma~\ref{lem:short} at these budgets. At a sufficiently late selected disagreement its soundness forces a positive instance missed by the short verifier. There is an accepted table, and any shallow accepted table would imply acceptance by the second part of the lemma. This proves~\eqref{eq:record}. The polynomial and depth coefficient of the short verifier depended on \(k\). The tester \(W\) was fixed before \(k\).
\end{proof}

\subsection{A clock that reads only the past}\label{sub:clock}
Finite search decides the record predicate, since depth-bounded circuits unfold to bounded trees. Following \cite[Section~2]{transfer}, on input \(h\) run the decision procedure for at most \(h\) steps on each pair \(k\le i<h\) with \(1\le k\le\fl{\log\fl{\log h}}\). Take \(t(h)\) to be the largest level reported true, or zero if there is none. Use zero at small inputs where the logarithms are undefined.
This is polynomial time in unary \(h\), including the simulation cutoffs.

For fixed \(k\), a successful computation eventually fits every bound, so \(t(h)\to\infty\). Let \(h\) be the first record at level \(k\) with \(h\ge k\). If \(t(h)>k\), its report would come from an earlier \(i\ge t(h)>k\) satisfying \eqref{eq:record} at level \(k\), a contradiction. Thus the current index supplies a record at level \(t(h)\) for arbitrarily large \(h\). The verifier never needs to run the search for the current index.

Fix a sufficiently large index satisfying \eqref{eq:record} at level \(t(h)\), put \(t=t(h)\) and set
\[
 A=128t\ell(h),\qquad b=tA,\qquad d=tb .
\]
Choose a constant \(K\) once, sufficiently large for the estimates below. We will use only indices with \(h,t\ge K\). For any fixed \(K\), at arbitrarily large record indices we then have
\begin{equation}\label{eq:margin}
 W(h,T)=1\ \Longrightarrow\ \DM(T)>d+K(b+\ell(h)).
\end{equation}
Indeed the right-hand bound divided by \(\ell(h)\) is \(128t^3+K(128t^2+1)\), eventually at most \(t^4\). Call an index \emph{good} if at least one table passes and~\eqref{eq:margin} holds. The clock has no test for goodness.

\section{A polynomial chain for a fixed hard function}\label{sec:chain}
While \(T\) generates challenges, we want to compute a fixed table \(H_b\) on \(3(b+1)\) address bits, of De Morgan depth greater than \(b\). The formal version of Kannan's diagonal method~\cite{kannan} in CSLib Frontier~\cite{frontier} provides its bits through one fixed polynomial-space language. Padding an address to length \(2^b-1\) gives the required arity. A depth-\(b\) circuit would unfold to a tree with at most \(2^b\) internal gates, contradicting the size threshold used to define \(H_b\).

For the counting argument, there are \(2^{2^{3(b+1)}}\) tables. A circuit of size at most \(2^b\) on \(3(b+1)\) bits has an \(O(b2^b)\)-bit description. Thus at least one table is missed. At padded length \(2^b-1\) both an entire table and a counter for the candidate circuits take polynomial space. Enumerate tables, testing agreement with every small circuit, and return the requested bit of the first table missed. The choice is fixed across all addresses. The verifier will never carry out this exhaustive search.

\begin{lemma}[Chain for a table entry]\label{lem:chain}
There is a fixed positive integer \(c\) such that, for all large \(b\), the following construction works. Put
\[
 s=2^{cb},\qquad w=2cb+4,\qquad q=2^w=16s^2 .
\]
Given an address \(z\) padded as above, a polynomial-time procedure in the padded length supplies a bit \(\gamma_z\), a terminal function and a list of instructions defining
\[
 P_0,\ldots,P_M\colon\F_q^u\longrightarrow\F_q,\qquad u\le M,\quad M+1\le s .
\]
Their restrictions to affine lines have degree at most \(s\), and
\(H_b(z)=1\) exactly when \(\gamma_z=1\) and \(P_M(0)=1\).
Each step uses only two child values obtained by setting a single coordinate to zero and one.
\end{lemma}
\begin{proof}
Use the polynomial-space reduction to prenex quantified CNF in~\cite{frontier}. Its decision predicate includes a syntactic test \(\gamma_z\) for closure and nonempty clauses of width at most three. Keep this bit separate. Some intermediate functions will be used even when \(\gamma_z=0\), so the chain must then be defined too. Take the first three literals, repeating the first to fill a short nonempty clause. For an empty clause use three copies of the literal requiring variable zero to be false. List both names from each quantifier round in order. Map each name to its first occurrence in this list, and absent names to one additional coordinate. With \(r\) rounds and \(j\) clauses the dimension including the selectors is \(u=2r+1+j\), independent of the largest binary name.

We use the short-field arithmetization of~\cite[Section~3]{transfer}, following the polynomial evaluation method of~\cite{shamir,TV,chen}. For a clause \(j\) let \(M_{ji}(x)\) be the indicator that literal \(i\) is false, represented by \(x_v\) or \(1-x_v\). Append one universally quantified bit \(y_j\) per clause, inside the existing prefix. Use
\[
 P_0(x,y)=1-\sum_j y_j\prod_{i=1}^3 M_{ji}(x).
\]
Its degree is at most four. If a clause fails, choosing just its selector exposes the failure even in characteristic two. If all clauses hold, every choice gives one.
The terminal value is Boolean on the Boolean cube because the field has characteristic two. For example, if two clauses fail, setting both selectors to one hides the pair. Setting only the first to one still disproves the universal claim.

Write \(L=P(x[i\gets0])\), \(R=P(x[i\gets1])\). The three instructions forming the next function are
\begin{align*}
 \text{universal quantification}&\qquad LR,\\
 \text{existential quantification}&\qquad 1-(1-L)(1-R),\\
 \text{linearization}&\qquad (1-x_i)L+x_iR .
\end{align*}
Linearization preserves all Boolean values. First sweep through the coordinates, linearizing each. Then eliminate quantifiers from the inside out, with a full sweep after each elimination. A sweep gives the multilinear interpolation of the function on the Boolean cube, of total degree at most \(u\). In particular an eliminated variable cannot reappear on the Boolean cube. At the end evaluation at the zero vector gives the truth value when the syntactic test succeeds.

For the intermediate line degrees, fixing one coordinate in a line gives another affine line, possibly constant. Thus a quantifier at most doubles the current degree and one linearization adds at most one. A bound throughout is \(\max(4,2u)+u\). For \(v\) quantifiers including the selectors there are \(u+v(u+1)\) instructions. Both counts are polynomial in the padded length, so increasing \(c\) once gives the stated bounds.
\end{proof}

\subsection{Checking a point}
Consider a tuple \(Q_0,\ldots,Q_m\) of proposed functions for the initial part of this chain, \(0\le m\le M\). We want to certify the single statement \(Q_m(x)=P_m(x)\). Fix \(s+1\) distinct field elements in bit order. At step \(j+1\), with point \(x\) and coordinate \(i\), interpolate a univariate polynomial \(R\) of degree at most \(s\) from the \(s+1\) proposed values \(Q_j(x[i\gets\alpha])\). Perform the following checks.
\begin{enumerate}
\item Apply the specified parent instruction to \(R(0),R(1)\) and \(x_i\) and compare with \(Q_{j+1}(x)\).
\item At a fresh challenge \(a\), check \(R(a)=Q_j(x[i\gets a])\), then continue with that child and point.
\end{enumerate}
At step zero compare with \(P_0\) directly. The tuple is fixed before any challenges are given.

\begin{lemma}\label{lem:uniform}
The true functions pass on every challenge vector. For independent uniform challenges, a false starting value passes with probability at most \(ms/q\le 1/8\).
\end{lemma}
\begin{proof}
For honest functions interpolation recovers the entire true line. Suppose a false parent passes the endpoint check. If \(R\) were the true line polynomial, both endpoints would be correct, so the parent would be correct too. The difference from the true polynomial is nonzero of degree at most \(s\). Conditioned on the preceding rounds, a fresh challenge is a root with probability at most \(s/q\). Outside this event the child is false or the test rejects. A false terminal value is detected with certainty. Sum over the \(m\) possible transitions. The argument never bounds the degree of a proposed function.
\end{proof}

\subsection{The depth of checking all rounds}\label{sub:local}
Say that a field function \emph{fits} depth \(D\) if, for every Boolean input length and every substitution whose coordinate bits have depth at most \(v\), each output bit has depth at most \(v+D\). Represent the field in the power basis modulo the first monic irreducible polynomial of degree \(w\) in the fixed bit enumeration. Trial division over binary polynomials finds it in time polynomial in \(2^w\), uniformly in \(w\). This condition follows from circuits of depth \(D\) on the \(uw\) input bits by composition. Conversely the identity substitution supplies those circuits. We use the substitution formulation so that the cost of a further parent instruction is explicit.

A function of at most \(3w\) bits can be evaluated by its truth table at depth at most
\(\beta(w)=69(3w)+75\), using a balanced disjunction of conjunctions. This loose bound covers any instruction on three field elements, as well as field multiplication by a constant. Addition of \(l\) elements reduces to bitwise parity, of depth \(O(\ell(l))\). Thus the terminal fits at depth \(O(w+\ell(s))\), by computing all clause terms in parallel. One further instruction above a child of depth \(D\) fits at depth \(D+\beta(w)+1\), including the constants at substituted coordinates.

\begin{lemma}\label{lem:depth}
If all proposed functions through \(m\) and the true terminal fit \(d\), the Boolean test for a fixed starting point, as a function of \(mw\) challenge bits, has depth \(d+O(w+\ell(s))\).
\end{lemma}
\begin{proof}
For each round and coordinate the current value is either an initial constant or the latest challenge to have replaced it. The sequence of coordinates is fixed by the instructions. All required inputs to the proposed circuits are therefore available at depth one, including those for the interpolation sites. Run these circuits in parallel.

For each site \(\alpha\) the Lagrange coefficient at \(a\) is a fixed function of its \(w\) bits. Compute the coefficients by their truth tables and sum the products with the proposed site values by parity. Equivalently one may precompute the interpolated answers for every \(a\) and select the requested one. The remaining endpoint and equality tests take \(O(w)\) depth. A balanced conjunction over all rounds and the terminal comparison adds \(O(\ell(m+1))\). In particular \(d\) is paid once on each path.
\end{proof}

\section{Deterministic certificates from hard tables}\label{sec:cert}
We next remove the independent challenges. The generator is computed from the particular accepted table named in the certificate. A prover is free to choose the most favorable table, which is why Proposition~\ref{prop:records} controls the minimum depth.

\subsection{Two reconstruction bounds}
We specify the finite bounds from the depth-preserving hardness amplification in CSLib Frontier~\cite{frontier}, in the form adapted in~\cite{artifact}. They concern any Boolean table \(f\) of arity \(k\) and integer \(l\ge1\). Write \(\amp_l(f)\) for the amplified Boolean function of the library's depth-preserving version of the Babai--Fortnow--Nisan--Wigderson construction~\cite{bfnw} and \(\samp_l(f)\) for its Nisan--Wigderson generator~\cite{nw} with \(l\) output bits. Write \(g\) and \(\sigma\) for their respective input lengths. The bounds we use are
\begin{align}
 g&\le (k+3)^{20}(\ell(l)+10),&
 \sigma&\le(k+3)^{45}(\ell(l)+10)^2,\label{eq:seed}\\
 \rec(k,l)&=10^5(\ell(k)+\ell(l)).\notag
\end{align}
Here \(\rec\) is an upper bound on the additive depth of reconstruction. We recall the two guarantees separately.
\begin{enumerate}
\item If a depth-\(v\) circuit predicts \(\amp_l(f)\) with success probability at least \(1/2+1/(12l)\), then \(\DM(f)\le v+\rec(k,l)\).
\item If the acceptance probabilities of a depth-\(v\) circuit on \(\samp_l(f)\) of a uniform seed and on \(l\) uniform bits differ by more than \(1/12\), then \(\DM(f)\le v+\rec(k,l)\).
\end{enumerate}

For clarity, the amplification evaluates a low-degree extension of the table on a field grid, takes an inner product with a mask, and takes the XOR of independent copies. The first guarantee uses the XOR decoding, Hadamard decoding and interpolation with majority stages of~\cite{frontier}. We give these steps for the variant needed for arbitrary \(P_m\) in Section~\ref{sec:recover}. The sample evaluates the amplified function on the seed subsets of a greedy design. In the second guarantee one first replaces the output bits by independent bits one at a time. A hybrid gap exceeding \(1/(12l)\) gives a predictor for one position. Fix randomness outside its seed subset. Each earlier output now depends on only the intersection with that subset, of size \(O(\ell(l))\), and can be supplied by a hardwired truth table. This costs additive depth \(O(\ell(l))\). The remaining reconstruction is the same. The displayed constants include this initial step.

We use the finite estimates for unrestricted pairs \(k,l\). In particular, the amplified input length grows polynomially in \(k\) and \(\ell(l)\), even when \(l\) is exponential in \(k\). These constructions are uniform given the explicit table. The extension can be evaluated by summing over the grid, and the design search can enumerate subsets of the seed coordinates in time polynomial in \(2^\sigma\) and the explicit data. We will pay for enumerating all seeds.

\subsection{A certificate for one point}
For stage \(m\) and starting point \(x\) require the following data and checks.
\begin{enumerate}
\item Give \(T\) with \(W(h,T)=1\).
\item Give one tuple of depth-\(d\) circuits for the bits of proposed functions \(Q_0,\ldots,Q_m\).
\item For each seed, interpret \(\samp_{mw}(T)\) as \(m\) field elements and run the test of Lemma~\ref{lem:uniform} at \(x\). Require every test to pass. At \(m=0\) just check the terminal directly.
\end{enumerate}
The \(T\) and tuple are fixed across the seed enumeration. Acceptance may depend on \(x\).

\begin{proposition}[Pointwise certification]\label{prop:cert}
At every sufficiently large good index, every passing certificate has \(Q_m(x)=P_m(x)\). If all true functions through \(m\) fit \(d\), there is one certificate that passes at every point and gives the true value there.
\end{proposition}
\begin{proof}
For the second assertion, take any accepted table and the true functions. The first assertion is immediate for \(m=0\). Otherwise fix a passing certificate with a false answer at \(x\). The Boolean test on the challenge bits accepts the sample with probability one and independent bits with probability at most \(1/8\). Since \(7/8>1/12\), the second reconstruction guarantee and Lemma~\ref{lem:depth} give
\[
 \DM(T)\le d+O(w+\ell(s))+10^5\big(\ell(p(h))+\ell(mw)\big)
 \le d+K\big(b+\ell(h)\big).
\]
Indeed \(p(h)=h+O(\log h)\), \(m\le s\), \(w=2cb+4\), and \(\ell(s)=cb+1\). The constants are uniform in the address, tuple and starting point. This contradicts~\eqref{eq:margin}.
\end{proof}
No statement about the proposed function away from \(x\) follows from passing at \(x\). We will check each point at which the output uses a value.

\section{Recovering a polynomial from a predictor}\label{sec:recover}
The second amplification applies to a function that is already low degree. Here we can use the whole field domain without constructing the grid extension. Let \(P\colon\F_q^u\to\F_q\) have degree at most \(s\) on each affine line, with \(s+2\le q=2^w\). For an integer \(e\ge0\), set
\[
 l=2^e,\quad \Delta=12w(s+1),\quad
 R=\Delta(\fl{\log(24l)}+2).
\]
On \(R\) independent blocks of \(uw+w\) bits define
\begin{equation}\label{eq:xor}
 X_e(P)\big((x_i,y_i)_{i=1}^R\big)
   =\bigoplus_{i=1}^R \ip{\operatorname{bits}(P(x_i))}{y_i}_{\F_2}.
\end{equation}
The first \(uw\) bits of a block specify a field point \(x_i\), and the remaining \(w\) bits give the mask \(y_i\).

\begin{lemma}[Recovery with additive depth]\label{lem:point}
Allow unused trailing input bits. If a depth-\(v\) circuit has correlation greater than \(2^{-e}\) with \(X_e(P)\), then every bit of \(P\) is computable everywhere at depth at most
\begin{equation}\label{eq:odd}
 v+2+10^5\big(\ell(u)+\ell(w)+\ell(s)+e+1\big).
\end{equation}
\end{lemma}
\begin{proof}
Complement the predictor if needed and fix the unused bits by averaging. The resulting circuit has depth at most \(v+2\) and succeeds with probability at least \(1/2+1/(12l)\). The same reduction applies to \(\amp_l(f)\).

\paragraph{From XOR to a single block.}
Let \(F(x,y)=\ip{\operatorname{bits}(P(x))}{y}_{\F_2}\). We use the hard-core argument of Impagliazzo~\cite{Impagliazzo} in the finite majority form of~\cite{frontier}. Put \(\delta=1/\Delta\) and \(\epsilon=1/(24l)\). The finite lemma gives a majority of at most
\[
 J=3(24l)^2\Delta^2+1
\]
signed single-block restrictions of the predictor, with error at most \(\delta\) for \(F\). Here is the bias estimate and the reason for this size. If \(\nu\) is uniform on a block and \(\delta\mu\le\nu\), write \(\nu=\delta\mu+(1-\delta)\nu'\). Expand the product of \(R\) such mixtures. In a term containing a \(\mu\)-block, fixing all other blocks restricts the predictor to one block and fixes the sign of the remaining XOR. If every signed restriction had success at most \(1/2+\epsilon\) on \(\mu\), the full success would be at most
\[
 \tfrac12+\epsilon+(\tfrac12-\epsilon)(1-\delta)^R
 <\tfrac12+1/(12l).
\]
The strict inequality follows from \((1-\delta)^R\le \exp(-R/\Delta)\). Thus each such distribution admits a successful restriction. The finite minimax argument gives one mixture of restrictions with this advantage against every admissible distribution.

For the majority bound, let \(p(z)\) be the mixture's success probability at block \(z\). Take the points with smallest \(p\) up to uniform mass \(\delta\), splitting a tied atom if necessary. Their conditional law is admissible, so their mean success is at least \(1/2+\epsilon\). Write \(1/2+\tau\) for their largest \(p\), with \(\tau\ge\epsilon\). At least a fraction \(\epsilon/\tau\) of this mass has \(p>1/2\), since the positive excess there is at most \(\tau\) per point. The majority of \(J\) independent draws is correct on these points with probability at least \(1/2\), as \(J\) is odd. Outside the chosen mass the error is at most \(1/(4J\tau^2)\) by the variance bound. The expected total error is therefore at most
\[
 \delta-\frac{\delta\epsilon}{2\tau}+\frac{1}{4J\tau^2}\le\delta ,
\]
using \(J\ge3/(\epsilon^2\delta^2)\). Fix a successful list of restrictions. All copies run in parallel.

\paragraph{From bits to field values.}
Write \(A(x,y)\) for the resulting predictor of \(F\). For a uniform mask \(y\), use
\(A(x,y)\oplus A(x,y+e_j)\) to predict output bit \(j\), where \(e_j\) is the \(j\)-th unit vector. Both masks are uniform. The union bound over the \(2w\) queries and averaging over \(y\) give a fixed mask for which the decoded field function \(G\) satisfies
\[
 \Pr_x[G(x)\ne P(x)]\le 2w/\Delta=1/(6(s+1)).
\]

\paragraph{From almost every point to every point.}
Fix \(s+1\) distinct nonzero field elements \(\alpha_i\). For a point \(z\) and a uniform direction \(a\in\F_q^u\), each \(z+\alpha_i a\) is uniform. With probability at least \(5/6\), all \(G(z+\alpha_i a)\) are correct, and interpolation at zero recovers \(P(z)\). For each bit choose \(4uw+3\) independent directions and take a majority. For a fixed \(z\) the failure probability is at most \(\exp(-2(4uw+3)/9)<2^{-uw}\) by the bounded-difference tail bound for independent bits. A union bound fixes directions working simultaneously at all \(2^{uw}\) points.

The directions are circuit constants. Translation is a fixed bit flip in characteristic two, and the interpolation map for fixed nodes is binary linear. Thus each bit is a parity of at most \((s+1)w\) bits followed by majority over directions. There is one copy of the predictor on each path. To see the slack in~\eqref{eq:odd}, a majority of \(j\) inputs costs at most \(2+23\lceil\log(j+2)\rceil\) and parity costs at most \(6+69\lceil\log((j+1)^2+1)\rceil\) in the depth bounds of~\cite{frontier}. Substitute \(J\), \((s+1)w\) and \(4uw+3\) in these bounds and add the constant-depth mask and sign operations. Their sum fits the last term in~\eqref{eq:odd}.
\end{proof}

\section{One language for both outcomes}\label{sec:branches}
The preceding arguments do not decide whether all the true functions in every chain fit \(d\). We now specify a language for both possibilities before selecting any hard length.

Fix \(K\) large enough for the preceding estimates and for the bounds below. In particular take \(K\ge10^6\), large compared with \(c,c_0\), and use only \(h,t(h)\ge K\). For each such index use the two types of lengths
\begin{align*}
 n_{\rm even}&=2(2^A+h),\\
 n_{\rm odd}&=2\big(2^{100(c+1)b}+\langle h,\langle z,m\rangle\rangle\big)+1 .
\end{align*}
Here \(\langle\cdot,\cdot\rangle\) is the natural number pairing function, \(z\) denotes the integer with the \(3(b+1)\) address bits, and \(0\le m<M\) for its chain. Require each tag following the displayed power of two to be smaller than that power. Parity distinguishes the alternatives. Removing the leading one from \(\fl{n/2}\) recovers the tag. Inverting the pairing recovers \(h,z,m\) in the odd case, and \(h\) determines the width of \(z\), including its leading zeros. A verifier may guess and check this decoding, since it is unique.

\paragraph{Even lengths.}
Set \(e=\fl{b/K}\). Guess a table \(Y\) on \(3(b+1)\) bits. At each address \(z\) require a certificate as in Section~\ref{sec:cert} at stage \(M\) and point zero of its chain. Require
\[
 Y(z)=1 \quad\Longleftrightarrow\quad \gamma_z=1\ \text{and}\ Q_M(0)=1 .
\]
Different addresses may use different certificates, including different \(T\)'s. Accept if all checks pass and \(\amp_{2^e}(Y)\) on the active input bits is one.

\paragraph{Odd lengths.}
Set \(e=\fl{d/K}\). Parse the active bits as the blocks of~\eqref{eq:xor}. Require a single table and tuple through \(m\) passing the point test at \emph{every} block's point \(x_i\) for address \(z\). Accept if the XOR in~\eqref{eq:xor}, evaluated with \(Q_m\), is one.

In both cases membership means existence of the indicated data. Ignore trailing input bits, rejecting if the active bits do not fit. Reject other lengths. This defines a language \(L\) even where a predictable accepted table might defeat the point test. Neither goodness of \(h\) nor failure of any depth bound is a membership test.

\begin{lemma}[Lengths]\label{lem:length}
All indicated tags and active inputs fit for sufficiently large allowed indices. Both lengths exceed \(h\) and are at least \(2^A\). We have \(\ell(n_{\rm even})\le KA\) and \(\ell(n_{\rm odd})\le Kb\).
\end{lemma}
\begin{proof}
We have \(h<2^A\). The pairing of two numbers less than \(2^j\) is less than \(2^{2j}\), by the square bound on natural pairing. Use this twice with \(j=(6+c)b\), since \(z<2^{3(b+1)}\) and \(m\le2^{cb}\). This gives the odd tag bound. For exponent \(B\) and a fitting tag, either parity has bit length \(B+2\), giving the claimed upper bounds.

The even active length by~\eqref{eq:seed} is at most \((3(b+1)+3)^{20}(e+11)\). Its logarithm is \(O(\log(b+2))=o(A)\) since \(b=tA\) and \(t\le A\). The odd active length is \(R(uw+w)\). Here \(R=12w(s+1)(\fl{\log(24\cdot2^e)}+2)\), \(u\le s\), \(w=2cb+4\) and \(e\le d=tb\le b^2\). Its logarithm is at most \(2cb+O(\log(b+2))\), below \(100(c+1)b\).
\end{proof}

\begin{proposition}[Selecting a hard slice]\label{prop:branch}
At every sufficiently large good index there is an indicated length \(n\) at which \(\rho(L_n,g)\le2^{-e}\) for all \(g\) with \(\DM(g)\le e\), with \(e\) as defined for its parity.
\end{proposition}
\begin{proof}
If all functions in every chain fit \(d\), Proposition~\ref{prop:cert} gives certificates for the true entries at every address and forces every certified entry to be correct. Lemma~\ref{lem:chain} therefore gives
\(L_n=\amp_{2^e}(H_b)\) on the even length, ignoring trailing bits. A predictor of larger correlation, after fixing those bits and the sign, would yield
\[
 \DM(H_b)\le e+2+10^5\bigl(\ell(3(b+1))+e+1\bigr)\le b
\]
by the first reconstruction guarantee. This contradicts the choice of \(H_b\).

Otherwise choose an address with a failing function, as in Figure~\ref{fig:odd}. Since the terminal fits \(d\), the least failing stage is \(m+1\). At the corresponding odd length the true tuple through \(m\) supplies a common certificate for every query. Conversely a passing certificate gives the true value at every point used in the XOR. Thus \(L_n=X_e(P_m)\) with padding. If correlation exceeds \(2^{-e}\), Lemma~\ref{lem:point} and one further instruction give depth at most
\[
 e+2+10^5\bigl(\ell(u)+\ell(w)+\ell(s)+e+1\bigr)+\beta(w)+1
 \le d
\]
for all bits of \(P_{m+1}\), also under substitution with the corresponding additive cost. Indeed the terms independent of \(e\) are \(O_c(b)\), while \(d=tb\) and \(e\le d/K\). This contradicts the first failure.
\end{proof}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,line width=.65pt]
\draw[-{Stealth}] (-.4,0)--(12,0);
\foreach \x/\s in {0.4/{0},2.45/{1},5.4/{m},7.8/{m+1},11/{M}}{
 \fill (\x,0) circle (1.7pt);
 \node[below=3pt] at (\x,0){\(P_{\s}\)};
}
\node at (3.9,-.38){\(\cdots\)};
\node at (9.45,-.38){\(\cdots\)};
\draw (0.08,.27)--(0.08,.48)--(5.73,.48)--(5.73,.27);
\node[above] at (2.9,.52){one tuple certifies these stages};
\draw[-{Stealth}] (7.8,.94)--(7.8,.16);
\node[anchor=west] at (7.92,.77){first failure};
\draw[-{Stealth}] (5.4,-1.3)--(5.4,-.69);
\node[below] at (5.4,-1.26){amplify the preceding function};
\end{tikzpicture}
\caption{The odd length encodes the address and \(m\). A predictor for the indicated amplification would recover \(P_m\) with enough depth left for the next instruction. The verifier only checks through \(m\).}\label{fig:odd}
\end{figure}

\section{The time bound and the common set}\label{sec:time}
\subsection{A uniform verifier on explicit data}
The mathematical definition of \(L\) quantifies over circuit functions and all seeds. To verify the time bound we must implement the quantifiers without expanding an arbitrary binary parameter into a list of exponential length.

\begin{lemma}\label{lem:clock}
There is a polynomial-time verifier on the word and explicit witness, sound for \(L\) on every input. Each member of length \(n\) has an accepting witness of length at most \(2^{h^{62}}\) for an \(h\) with \(2^{A}\le n\).
\end{lemma}
\begin{proof}
The verifier tries the possible splits of a witness into a unary prefix of length \(h\) and encoded data. It recomputes \(t(h)\) and checks the length and tags. The data include unary padding of length \(p'\) and a guard \(p'\ge 2^{h^{60}}\), checked by binary comparison. The remaining data give the branch parameters, any proposed whole table, and lists of evidence containing the accepted tables and the bit circuits. Each circuit code carries a unary capacity. Parsing and checking the depth can therefore be done in time polynomial in the given string, even for an invalid description.

For completeness take \(p'=2^{h^{60}}\). We check why this suffices. Uniformly over \(t\le\fl{\log\fl{\log h}}\), eventually
\[
 p(h)\le2h,\quad 100(c+1)b\le h,\quad d\le h,\quad w\le h,\quad
 \ell(mw)\le h\quad(m\le s).
\]
Thus~\eqref{eq:seed} gives \(\sigma\le(2h+3)^{45}(h+10)^2\le h^{55}\) for a point test. The enumeration of \(2^\sigma\) seeds fits the padding. The field tables, all \(2^{3(b+1)}\) addresses, the \(2^{p(h)}\) challenge table bits and the padded reductions fit within polynomial cost in the padding as well.

For a proposed field function fitting \(d\), unfold each output bit on \(uw\) inputs to a tree of size at most \(2^d\). A single-output gate list with unary capacity and framed addresses has a code of length at most \((uw+2^d+2)^3\) in the construction. A tuple through \(m\), including list framing, has bound
\[
 (m+1)\big(2w\big(2(uw+2^d+2)^3+1\big)+1\big)\le p',
\]
since \(u,m\le2^h\) and \(w,d\le h\). Conversely verified bit circuits give fitting functions by substitution. Replacing a passing tuple by these bounded representations preserves all its answers, even at indices where correctness of its answers is unknown. There are at most \(2^{3(b+1)}\) such bundles. The framed proof data therefore have length at most \(2^{h^{61}}\) for large \(h\). Adding the unary prefix gives \(2^{h^{62}}\).

On arbitrary data, loops over computed powers are capped by the supplied padding, and table routines also bound their work by the explicit lists. This applies to constructing the field and the interpolation sites, evaluating the generator, enumerating the seeds and testing each round. Field operations use the chosen modulus on binary words. Lagrange interpolation uses the fixed distinct sites, so all calls have cost polynomial in the data lengths. The nesting of these loops is fixed. The guards ensure that no cap alters the specified operation on an accepting input. In particular guessing less padding cannot shorten the universal check. The threshold \(K\) is chosen after these uniform estimates so they hold at all admitted indices. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:clock}, since \(n\ge 2^A\) on a valid encoding and \(t(h)\to\infty\), every fixed power \(h^j\) is eventually at most \(n\). For bounded \(h\) the same estimate holds for large \(n\). Given \(r\), take \(j=124r\) to get \(h^{62}\le n^{1/(2r)}\). Any fixed polynomial in \(n+2^{h^{62}}+2\) is then \(O(2^{\fl{n^{1/r}}})\). A constant absorbs finitely many exceptional lengths. This proves membership for one language throughout the intersection.

\paragraph{One infinite set.}
At arbitrarily large good indices Lemma~\ref{lem:length} and Proposition~\ref{prop:branch} supply the following bounds for the same fixed \(K\). In either row a De Morgan circuit of depth at most \(e\) has correlation at most \(2^{-e}\).
\begin{center}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{lcc}
\hline
Selected length & Upper bound on \(1+\fl{\log n}\) & Depth \(e\)\\
\hline
Even & \(KA\) & \(\fl{b/K}\)\\
Odd  & \(Kb\) & \(\fl{d/K}\)\\
\hline
\end{tabular}
\end{center}
Choose a sequence of these indices tending to infinity, select one length per index and let \(I\) be their range. Since \(n\ge h\), the range is infinite. In either row \(e/\log n\) tends to infinity because \(b/A=d/b=t\). For any fixed \(a\), eventually \(e\ge 2a\ell(n)+1\). To convert arbitrary binary gates, compute each gate and its complement in parallel. Given both signs of each child, each output sign is a disjunction of at most two conjunctions, or a constant or literal. This costs two levels per gate and one initial level. Hence the estimate pays for the conversion and gives \(2^{-e}\le n^{-a}\). The finitely many earlier choices have bounded image, even if lengths repeat.

For the formula bound use the balancing estimate of~\cite{frontier}, in the tradition of Spira~\cite{Spira}. For minimum binary formula size \(S\), measured in input occurrences, the weighted binary depth is at most \(4\lceil\log S\rceil\) for \(S\ge1\). Converting to ordinary depth costs a factor of two and at most one extra level. Constant functions can be handled directly. If \(S\le n^a\), then \(\lceil\log S\rceil\le a\ell(n)\), so for \(n\ge2\) the resulting depth is at most \(2(8a+1)\log n\). Apply the depth conclusion at that larger fixed exponent on the very same \(I\). This gives at most \(n^{-a}\) correlation. An exact predictor has correlation one, which also rules out nonuniform \(\NC\).
\end{proof}

\appendix
\section{Formal statement and reproducibility}\label{app:check}
The declarations \texttt{Jet.nsubexp\_average\_case} and \texttt{Jet.nsubexp\_average\_case\_not\_nc\_one} have no hypotheses. Their \src{audit/verification.txt}{axiom reports} list only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. In particular, the informal results in \cite{acn,kintali,transfer} supply no axioms to the proof.
Table~\ref{tab:modules} locates the main steps in the pinned source~\cite{artifact}. With Git, Bash, tar, awk and elan available, run the following from its repository root.
\begin{center}
\texttt{./scripts/check.sh -{}-average-case}
\end{center}
The script uses the Lean 4.38.0-rc2 toolchain pinned by CSLib Frontier \cite{frontier}. In particular, the time hierarchy and depth-preserving reconstruction arguments adapt work by Samuel Schlesinger. The \src{upstream/README.md}{source notices} identify the imports and modifications.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}p{.39\linewidth}p{.56\linewidth}@{}}
\hline
Argument & Lean modules \\ \hline
Selected instances and packing & \jet{Unary}, \jet{Adversary}, \jet{Pack}, \jet{Minimum}\\
Uniform short verifier & \jet{Machine}, \src{Front/TableTransfer.lean}{\texttt{Front/TableTransfer}}\\
Record predicate and clock & \jet{Verifier}, \jet{Records}, \jet{SlowClock}\\
Quantifiers and line degrees & \jet{Terminal}, \jet{Linearize}, \jet{UniversalTable}\\
Pointwise soundness & \jet{ChainTest}, \jet{PassDepth}, \jet{Certificate}\\
Sampling and recovery & \jet{Even}, \jet{Seed}, \jet{OddXor}, \jet{OddLine}, \jet{Odd}\\
First failure and lengths & \jet{Failure}, \jet{Dichotomy}, \jet{TaggedHard}\\
Verifier and size estimates & \jet{Budget}, \jet{Runner}, \jet{StructuredProof}\\
Common set and theorem & \jet{Qualitative}, \jet{LeafBound}, \jet{AverageCase}\\ \hline
\end{tabular}
\caption{Proof locations. The verifier for the first step is extracted from the table construction used for worst-case hardness.}\label{tab:modules}
\end{table}

\paragraph{A convention about time.}
Here is the informal connection to a nondeterministic machine that halts on every branch. For a desired \(r\) take the verifier for \(3r\), set \(T=2^{\fl{n^{1/(3r)}}}\) and use its constant \(C\). Guess at most \(CT+C\) bits and simulate for at most \(CT+C\) steps. A fixed integer root can be computed in polynomial time in \(n\), and repeated doubling constructs a unary clock. Even a quadratic overhead in \(T\), plus polynomial time in \(n\), fits the desired bound. This model conversion is separate from the Lean statement.

\paragraph{Preparation.}
OpenAI Codex agents developed and reviewed the formalization and drafted this exposition. Lean checked the proof. The preprint has not undergone peer review.

\end{document}